\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs,geometry,xcolor,listings}
\usepackage[colorlinks=true,linkcolor=blue!45!black,urlcolor=blue!45!black,citecolor=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Jaelond Wrushen},pdftitle={The remaining strict-order question in Erdos--Graham Problem 415}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\dens}{\operatorname{dens}}
\title{The remaining strict-order question in Erd\H{o}s--Graham
Problem~415: natural totient orderings are not most frequent}
\author{Jaelond Wrushen}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
Erd\H{o}s and Graham's 1980 problem on consecutive Euler totients asks three questions about ordering patterns. Prior work of Pollack, Pomerance and Trevi\~no and of Chojecki gives negative answers to the positive-constant growth prediction and the first-missing-pattern conjecture. The third question asks whether the natural ordering is the most frequent.
The natural weak order is already known not to maximize frequency,
since at length two it is equality and has density zero. We address
the distinct strict-permutation interpretation, in which ties in the
reference tuple may be broken arbitrarily. At length four we show
that a single non-natural strict pattern has asymptotic density
at least $28629/612500>0.0467$, whereas the union of all four
tie-breakings of the natural ordering has density at most
$9884555413/250000000000<0.0396$. In particular natural tie-breaking
cannot restore the proposed extremality. The proof uses a joint
Chinese-remainder random-product limit and elementary moment
bounds; a short rational-arithmetic certificate verifies the only
finite calculation. Our new proof needs no prime number theorem, unproved hypothesis, or numerical approximation. The actual strict-frequency comparison, including all strict permutations and their natural union, is verified end-to-end in Lean~4. Together with the earlier results, this addresses all three questions under the two frequency conventions. We also identify a short consequence of earlier marginal estimates that improves the bound for the same explicit permutation to greater than $4927/37500$, with the natural union below $147/6250$.
\end{abstract}

\section{How the three questions are resolved}
Let $F(x)$ be the largest length for which every strict permutation occurs among consecutive totients up to $x$. Write $\log_j x$ for the $j$-fold iterated logarithm. On printed page 82 of \cite{EG}, Erd\H{o}s and Graham asked about the order of $F(x)$, whether the decreasing pattern is always the first absent pattern, and whether the pattern of $\phi(1),\ldots,\phi(k)$ is the most frequent.

\paragraph{Question 1: the growth prediction.}
The decreasing-block bound of Pollack, Pomerance and Trevi\~no \cite[Theorem~1.5]{PPT} already implies $F(x)=o(\log_3 x)$ and therefore excludes every proposed positive constant $c$ in $F(x)=(c+o(1))\log_3 x$. If $c=0$ is allowed, the literal statement with that value holds. Chojecki \cite[Theorem~1.1]{ChojeckiJuly} obtains the more precise strict-pattern asymptotic
\[
F(x)=\frac{\log_3 x}{\log_6 x}+(\alpha-\gamma+o(1))\frac{\log_3 x}{(\log_6 x)^2},
\qquad e^\alpha=\prod_p(1-1/p)^{-1/p},
\]
where $\gamma$ is Euler's constant. The same asymptotic is established there for the longest strictly decreasing block. These are cited results, not new theorems of the present article.

\paragraph{Question 2: the first missing pattern.}
Chojecki \cite[Proposition~1.2]{ChojeckiJuly} shows $F(826)=3$ although the four consecutive totients at $823,824,825,826$ are $822,408,400,348$, in strictly decreasing order. This disproves the proposed first-missing-pattern rule. The finite counterexample is also verified in the cited subsequent formalization \cite{Nashar}.

\paragraph{Question 3: frequency.}
Under the weak-order convention, the answer is negative by Erd\H{o}s's adjacent-totient density theorem \cite{Erdos36}, as applied explicitly by Chojecki \cite[Proposition~1.3]{ChojeckiJuly}. But the reference tuple contains ties, and the first question of the original problem counts $k!$ permutations. Under a strict-permutation convention one must resolve those ties. The new theorem in this article answers that remaining question: one strict pattern beats the union of every natural tie-breaking at length four. In particular no choice of strict tie-breaking of the natural tuple can maximize frequency at every length.

The prior work and the new strict-frequency theorem thus give a collective resolution of all three questions with the interpretations specified above. The contribution of this article is an explicit witness permutation and a self-contained quantitative proof of its dominance. As explained below, both the existence of a strict-frequency counterexample and a stronger bound for the same named permutation follow by combining prior distribution estimates with elementary congruence arguments. We claim neither novelty of those estimates nor priority over the earlier solutions. The accompanying Lean development verifies the new theorem end-to-end; the results for the first two questions and the weak-order frequency question are cited from their respective sources, including Nashar's separate formalization of the earlier resolution \cite{Nashar}.

\section{The question and the strict-frequency distinction}
Let $\phi$ be Euler's totient function. In their monograph
\cite[p.~82]{EG}, Erd\H{o}s and Graham posed three questions about
order patterns of consecutive totient values. These are now catalogued
as Erd\H{o}s Problem \#415. The third asks whether the ordering
inherited from $\phi(1),\ldots,\phi(k)$ is the most likely among
consecutive blocks of length $k$.

There are two conventions to distinguish. If equality in the
reference tuple is retained, its natural \emph{weak} order at $k=2$
is the tie $\phi(1)=\phi(2)=1$. Erd\H{o}s's density result for
adjacent totients \cite{Erdos36} already shows that this tie has density zero, while
each of the two strict orders has density $1/2$.
Chojecki's July 2026 manuscript \cite[Proposition 1.3]{ChojeckiJuly}
explicitly uses this weak-order counterexample for the third
question. Nashar's subsequent Lean formalization
\cite[Theorem 2.1(3), Section 6]{Nashar} proves the same weak-order
comparison. The April 2026 manuscript posted by Chojecki
\cite[Section 5]{ChojeckiApril} had already distinguished the
strict occurrence question from the natural-order question.

On the other hand, the original problem counts $k!$ permutations.
If the intended natural pattern is one of these strict permutations,
then ties in $\phi(1),\ldots,\phi(k)$ must be broken. At $k=2$ the
weak-order counterexample no longer suffices: both tie-breakings
have the same density $1/2$. We prove a negative answer even if
one is free to choose the most favorable tie-breaking, and indeed
even if one aggregates all possible strict tie-breakings.

Write $\sigma=(i_1,\ldots,i_k)$ for the strict order
$\phi(n+i_1)<\cdots<\phi(n+i_k)$. Define its frequency by
\[
 d(\sigma)=\lim_{X\to\infty}\frac1{\lfloor X\rfloor}
 \#\{1\le n\le X:\phi(n+i_1)<\cdots<\phi(n+i_k)\},
\]
provided the limit exists. For the rest of the paper $k=4$.
Since $(\phi(1),\phi(2),\phi(3),\phi(4))=(1,1,2,2)$,
every natural strict tie-breaking belongs to the event
\[
 \mathcal N(n):\quad
 \max\{\phi(n+1),\phi(n+2)\}<
 \min\{\phi(n+3),\phi(n+4)\}.
\]
Our competing event is
\[
 \mathcal A(n):\quad
 \phi(n+1)<\phi(n+3)<\phi(n+4)<\phi(n+2).
\]
It is a single strict permutation; its last entry is from the first
reference pair and its second entry is from the second reference pair,
so it is not natural under any tie-breaking.

\begin{theorem}\label{thm:main}
The natural densities of all strict patterns of length four exist.
Moreover,
\[
 \dens(\mathcal N)\le \frac{9884555413}{250000000000}
 <\frac1{25}
 <\frac{28629}{612500}\le \dens(\mathcal A).
\]
Consequently one non-natural strict permutation occurs more frequently
than every natural strict tie-breaking, even more frequently than
their union.
\end{theorem}

This is a resolution of the tie-broken frequency interpretation of
the third question, not a first resolution of its already settled
weak form. The proof below is independent of the earlier
occurrence-threshold and first-missing-pattern results
\cite{PPT,ChojeckiJuly}. The December 2026 scope assessment \cite{audit} likewise separates the strict tie-breaking question. We make no claim of historical firstness.

\paragraph{Connection with earlier marginal estimates and a short existential proof.}
The existence of fixed-length ordering densities was already noted by Erd\H{o}s and Graham \cite[p.~82]{EG}. In addition, Luca and St\u{a}nic\u{a} \cite[Corollary~2.2]{LucaStanica} prove that all subset sums of consecutive totients in a slowly growing block are distinct for a set of starting points of density one; in particular, fixed four-block ties have density zero. Pomerance \cite[Eq.~(3), p.~7]{PomeranceCoprime}, citing Kobayashi \cite{Kobayashi}, gives the conditional density bound
\[
 \delta(1/2):=\lim_{H\to\infty}\frac{1}{H}\#\{m<2H:m\ \text{odd},\ \phi(m)/m\le 1/2\}<0.02352.
\]
All even $m$ have $\phi(m)/m\le1/2$. In a consecutive four-block, conditional on either starting parity the probability that at least one of its two odd entries has normalized totient at most $1/2$ is at most $2\delta(1/2)$. More precisely the same bound holds in the joint limiting law established below, by the marginal density and a union bound; no independence of these two entries is needed. Therefore with probability greater than $0.95296$ both even entries precede both odd entries in increasing order. There are exactly eight such strict permutations (two starting parities and two possible orders within each parity class); none is among the four natural tie-breakings. Consequently at least one of these eight non-natural permutations has density greater than $0.95296/8=0.11912$. Moreover the natural union requires the odd entry in the first pair to have normalized totient at most $1/2$, so its density is less than $0.02352$. Continuity of the marginal law at $1/2$ (see \cite[Section~3]{PomeranceCoprime}) justifies the normalized-to-actual comparison, or one can use the joint model below and its almost-sure absence of ties.

The same marginal estimate also gives a stronger lower bound for the named permutation $\mathcal A$. Let $H(t)$ denote the distribution function of the random Euler product over primes $p\ge5$ in the joint model below. Upon conditioning an integer to be odd, the event that it is divisible by $3$ has probability $1/3$, independently of the residual product. Thus
\[
 \delta(1/2)=\tfrac13 H(3/4)+\tfrac23 H(1/2),\qquad H(3/4)\le 3\delta(1/2).
\]
Condition on the block's starting integer $n\equiv5\pmod 6$, an event of probability $1/6$. The products truncated at primes $2,3$ in positions $(1,3,4,2)$ are $(1/3,1/2,2/3,1)$. The three successive strict comparisons all hold whenever the residual products in positions $3,4,2$ exceed $2/3,3/4,2/3$, respectively. Each residual product has marginal distribution $H$ by the Chinese remainder theorem and the limiting tail estimate, independent of the prescribed residue modulo $6$ (but not necessarily independent of the other residual products). By monotonicity of $H$ and the union bound the conditional failure probability is at most $3H(3/4)\le9\delta(1/2)$. It follows that
\[
 \dens(\mathcal A)\ge \frac{1-9\delta(1/2)}6
 >\frac{4927}{37500},\qquad
 \dens(\mathcal N)<\frac{147}{6250}.
\]
This is a stronger quantitative comparison for the \emph{same} specified permutation, from an earlier marginal estimate rather than from a new record for that marginal. We have not located either strict-frequency deduction in the earlier literature on Problem~415; the short argument limits the originality of the qualitative conclusion and quantitative bounds as consequences of known results. Theorem~\ref{thm:main} supplies a separate self-contained elementary proof and end-to-end Lean verification, without using the earlier numeric estimate. Neither the cited sharper estimate nor these two source-dependent refinements is formalized in the accompanying Lean files.

\section{The joint random-product limit}
Set $u(m)=\phi(m)/m$ for positive integers $m$. For each prime $p$,
let $R_p$ be a uniform random residue in $\Z/p\Z$, independently
over the primes. For $i=1,2,3,4$, write
\[
 I_{p,i}=\one_{\{R_p+i=0\ (\bmod p)\}},\qquad
 U_i=\prod_{p}(1-1/p)^{I_{p,i}}.
\]
For a fixed coordinate the variables $I_{p,i}$ are independent
Bernoulli variables of means $1/p$. Different coordinates are
\emph{not} assumed independent: at each prime their joint law is
determined by the same residue $R_p$. Because
$\sum_p\EE[I_{p,i}/p]=\sum_p p^{-2}<\infty$, the product
converges almost surely to a positive value (use
$-\log(1-1/p)\le 2/p$).

\begin{lemma}\label{lem:law}
The vector $(u(n+1),\ldots,u(n+4))$, with $n$ uniform in
$\{1,\ldots,N\}$, converges in distribution as $N\to\infty$ to
$(U_1,\ldots,U_4)$. With probability one its limiting coordinates
are pairwise distinct.
\end{lemma}
\begin{proof}
For a fixed cutoff $y$, truncate both products to $p\le y$.
The Chinese remainder theorem gives convergence of the empirical
truncated law to the corresponding random law, since a uniform
integer tends to uniform on the finite primorial.

For every index $i$ and positive integer $n$, the elementary
product inequality $1-\prod_j(1-a_j)\le\sum_j a_j$, for
$a_j\in[0,1]$, gives
\[
 0\le u_y(n+i)-u(n+i)
 \le\sum_{\substack{p>y\\p\mid n+i}}\frac1p .
\]
Its average over $1\le n\le N$ is at most
$(1+4/N)\sum_{p>y}p^{-2}$, as the entire range of possible
$n+i$ lies in $[1,N+4]$. The analogous expected error in the
random product is at most $\sum_{p>y}p^{-2}$. These bounds,
applied to bounded Lipschitz test functions, prove the claimed
joint convergence by first increasing $N$ and then $y$.

For distinct $i,j$, call a prime $p>4$ active when its residue
hits either $i$ or $j$. This has probability $2/p$; active
primes occur infinitely often almost surely by independence and
the divergence of $\sum_p1/p$. For completeness the latter
divergence follows from Euler's product lower bound for the
harmonic sum: convergence of $\sum_p1/p$ would bound the
partial Euler products uniformly, contradicting the unbounded
harmonic sums.

Condition on the active-prime set, on all primes $p\le4$, and
on the choices at the active primes except the first $m$.
The remaining $m$ choices are independent fair binary choices.
The logarithm of $U_i/U_j$ is strictly increasing in each of
these choices when the favorable choice is prescribed consistently.
Hence the binary vectors giving log ratio zero form an antichain
in the subset lattice on $m$ elements. Its size is at most
$\binom m{\lfloor m/2\rfloor}$: a random maximal chain
contains at most one antichain member, and a fixed $r$-subset
lies on that chain with probability $1/\binom mr$.
It follows that the conditional probability of equality is at
most $2^{-m}\binom m{\lfloor m/2\rfloor}$, which tends to
zero. The latter elementary limit follows, for instance, from
Stirling's formula. Averaging and then letting $m\to\infty$
shows $\PP(U_i=U_j)=0$.
\end{proof}

In the statement about empirical frequencies one may replace
$u(n+i)$ by $\phi(n+i)/n=(1+i/n)u(n+i)$: the discrepancy is
at most $4/n$, so its average tends to zero. All order events
in Theorem~\ref{thm:main} have boundaries contained in the
finite union of the equal-coordinate sets. By Lemma~\ref{lem:law}
these boundaries have limiting probability zero, and their
natural densities therefore equal their random-model probabilities.
In what follows all probabilities are computed in this exact
joint law.

\section{Elementary bounds for the large-prime tail}
If $B_p$ are independent Bernoulli variables of mean $1/p$, put
\[
 S_z=\sum_{p>z}\frac{B_p}{p}.
\]
For any coordinate, possibly conditioned on any prescribed residues
at primes at most $z$, this is the sum controlling loss from the
discarded prime factors. Its moments satisfy
\begin{equation}\label{eq:moments}
 \EE S_z=\sum_{p>z}\frac1{p^2},\qquad
 \EE S_z^2=\left(\sum_{p>z}\frac1{p^2}\right)^2+
 \sum_{p>z}\frac{1}{p^3}\left(1-\frac1p\right).
\end{equation}
There is no assumption here about correlations between different
coordinates.

We bound the sums using all integers coprime to $30$. For $z=5$
the allowed progressions start at
\[
 \mathcal R_5=(7,11,13,17,19,23,29,31),
\]
and for $z=19$ they start at
\[
 \mathcal R_{19}=(31,37,41,43,47,49,23,29).
\]
Every prime exceeding the cutoff belongs to one such progression.
For $s>1$ monotone integral comparison yields
\[
 \sum_{j\ge0}(a+30j)^{-s}
 \le a^{-s}+\frac{a^{1-s}}{30(s-1)}.
\]
Thus if
\[
 M(\mathcal R)=\sum_{a\in\mathcal R}
 \left(\frac1{a^2}+\frac1{30a}\right),\qquad
 V(\mathcal R)=\sum_{a\in\mathcal R}
 \left(\frac1{a^3}+\frac1{60a^2}\right),
\]
equation~\eqref{eq:moments} implies the exact upper bounds
\[
 \EE S_z\le M(\mathcal R_z),\qquad
 \EE S_z^2\le M(\mathcal R_z)^2+V(\mathcal R_z).
\]
The following strict inequalities are finite rational comparisons
(the appendix checks them directly):
\begin{equation}\label{eq:rationalmoments}
 \EE S_{19}<\frac3{200},\qquad
 \EE S_{19}^2<\frac3{5000},\qquad
 \EE S_5^2<\frac{47}{5000}.
\end{equation}
For orientation only, the computed upper bounds for the first two
quantities on cutoff $19$ are about $0.014408$ and $0.0005436$;
the second moment bound at cutoff $5$ is about $0.009307$.
These rounded values play no role in the inequalities.

\section{Upper bound for all natural tie-breakings}
Under $\mathcal N$ in the limiting model, the odd member of the
first pair of positions must have its normalized totient smaller
than the even member of the last pair of positions. The latter
has a factor $1/2$ and therefore value at most $1/2$. Conditioning
on $R_2$, the odd member is a fixed coordinate, and its prime
divisibility variables for odd primes retain their original
independent Bernoulli law. Consequently
\begin{equation}\label{eq:odd}
 \PP(\mathcal N)\le
 \PP\left(\prod_{p\ge3}(1-1/p)^{B_p}\le\frac12\right).
\end{equation}

Take $P_0=\{3,5,7,11,13,17,19\}$ and $D_0=\prod_{p\in P_0}p$.
For a subset $J\subseteq P_0$, let
\[
 a_J=\prod_{p\in J}(p-1),\quad b_J=\prod_{p\in J}p,\quad
 w_J=\prod_{p\in P_0\setminus J}(p-1).
\]
The probability that exactly $J$ is selected among the primes
in $P_0$ equals $w_J/D_0$ and the corresponding truncated value
is $a_J/b_J$. If $2a_J\le b_J$ take the trivial conditional
upper bound $1$. Otherwise, the product inequality used earlier
shows that the event in~\eqref{eq:odd} requires
\[
 S_{19}\ge 1-\frac{b_J}{2a_J}.
\]
By the first and second moment Markov inequalities and
\eqref{eq:rationalmoments}, the conditional probability is at
most $t_J$, where
\[
 t_J=\begin{cases}
 1,&2a_J\le b_J,\\[2mm]
 \displaystyle\min\left\{
 1,\frac3{200}\frac{2a_J}{2a_J-b_J},
 \frac3{5000}\left(\frac{2a_J}{2a_J-b_J}\right)^2
 \right\},&2a_J>b_J.
 \end{cases}
\]
This yields the finite rational upper bound
\[
 \PP(\mathcal N)\le \sum_{J\subseteq P_0}\frac{w_J}{D_0}t_J.
\]
We certify the sum by rounding \emph{upwards} each summand
to a multiple of $10^{-12}$. The appendix enumerates all
$2^7=128$ subsets and verifies
\[
 \sum_{J\subseteq P_0}
 \left\lceil 10^{12}\frac{w_J}{D_0}t_J\right\rceil
 =39538221652.
\]
Among them, the trivial, first moment and second moment upper
bounds are selected in $42,3,83$ cases respectively (ties in
the minimum are resolved in favor of the earliest bound).
It follows that
\begin{equation}\label{eq:upper}
 \PP(\mathcal N)\le
 \frac{39538221652}{10^{12}}=\frac{9884555413}{250000000000}.
\end{equation}

\section{A single non-natural pattern of greater density}
We now use only two residue classes. Condition on $R_p$ for
$p=2,3,5$ through the equivalent uniform residue $R\bmod 30$.
For $R=5$ and $R=29$, the truncated coordinate values in the
order $(1,3,4,2)$ are as follows:
\[
 \begin{array}{c|cccc|ccc}
 R&u^{(5)}_1&u^{(5)}_3&u^{(5)}_4&u^{(5)}_2&
 t_1&t_2&t_3\\
 \hline
 5&1/3&1/2&2/3&1&1/3&1/4&1/3\\
 29&4/15&1/2&2/3&1&7/15&1/4&1/3
 \end{array}
\]
Here, if successive truncated values are $a<b$, the threshold
$t=1-a/b$ for that pair is recorded in one of the final three
columns. For the larger coordinate $b$, a tail sum $S_5<t$
ensures that its full value exceeds $b(1-t)=a$. The smaller
coordinate's full value is at most $a$. Thus the three
adjacent strict inequalities follow when the three tail
thresholds hold. Each tail retains its marginal law conditional
on the residue $R$; there is no need to assert independence
of the three threshold events.

Using Markov's inequality with the third bound
in~\eqref{eq:rationalmoments} and the union bound, we obtain
\[
 \begin{aligned}
 \PP(\mathcal A\mid R=5)
 &\ge 1-\frac{47}{5000}(9+16+9),\\
 \PP(\mathcal A\mid R=29)
 &\ge 1-\frac{47}{5000}\left((15/7)^2+16+9\right).
 \end{aligned}
\]
Both residue classes have probability $1/30$.
Other classes can only increase the unconditional probability.
Adding the two inequalities yields
\begin{equation}\label{eq:lower}
 \PP(\mathcal A)\ge
 \frac1{30}\left[2-\frac{47}{5000}
       \left(2\cdot16+3\cdot9+(15/7)^2\right)\right]
 =\frac{28629}{612500}.
\end{equation}
Since the rational upper bound in~\eqref{eq:upper} is smaller
than $1/25$ and the lower bound in~\eqref{eq:lower} is larger
than $1/25$, Theorem~\ref{thm:main} follows.

\paragraph{Scope.}
The explicit lower and upper bounds are not claims about the
exact densities of either event, nor a classification of the
maximizing permutation at length four. They certify the strict
frequency comparison needed for the third question. The earlier results for questions 1 and 2 and the weak-order comparison, together with this theorem, resolve the three questions at the precise scopes described in Section~1. The proof above is an ordinary mathematical proof with an exact,
independently rechecked finite calculation. The same theorem also has
an end-to-end Lean~4 formalization, described in the next section;
no numerical certificate is trusted without proof.

\section{A finite-model proof and the complete Lean theorem}
The formalization uses an alternative anti-concentration argument
that avoids constructing a countably infinite probability space.
The elementary log-independence fact in this argument is also used
in the recent formal treatment \cite{Nashar}. We give a direct
finite proof to make the formal dependency transparent.

For a finite prime roster $T$, write $V_{T,i}=-\log U_{T,i}$,
where $U_{T,i}$ is the ratio product truncated to $T$. If
$T=S\sqcup T'$ then the residue space factors as
$\prod_{p\in S}\mathbb Z/p\mathbb Z\times
 \prod_{p\in T'}\mathbb Z/p\mathbb Z$, and
$V_{T,i}=V_{S,i}+V_{T',i}$ exactly.
For a fixed pair $i\ne j$ and $p>4$, the signed coefficient
$I_{p,i}-I_{p,j}$ has probabilities $1/p,1/p,(p-2)/p$ at
$1,-1,0$ respectively.

\begin{lemma}[Uniform finite anti-concentration]\label{lem:finiteanti}
For every $\rho>0$ and distinct $i,j\in\{1,2,3,4\}$, there
exist $\eta>0,z_0$ such that for every $z\ge z_0$,
\[
 \PP\bigl(\lvert V_{\{p\le z\},i}-V_{\{p\le z\},j}\rvert
     \le\eta\bigr)<\rho.
\]
In fact the same bound holds for every interval of length $2\eta$.
\end{lemma}
\begin{proof}
The real numbers $\log(p/(p-1))$, for distinct primes $p$,
are linearly independent over $\mathbb Z$. If a finite integer
relation were nonzero, exponentiating gives
$\prod_p(p/(p-1))^{a_p}=1$. At the largest prime $q$ with
$a_q\ne0$, the $q$-adic valuation of the rational product is
$a_q$, since every smaller numerator or denominator is less than
$q$ and $q-1$ is not divisible by $q$. This contradicts the
valuation of~$1$.

Choose a finite head $S$ of primes $>4$ with
\[
 \prod_{p\in S}(1-2/p)
 \le\exp\bigl(-2\sum_{p\in S}1/p\bigr)<\rho .
\]
Such a head exists by divergence of prime reciprocals. The
finitely many distinct signed head sums of logarithms have a
strictly positive minimum separation, say $\Delta$. Choose
$2\eta<\Delta$ and $z_0\ge\max S$.
For every fixed complementary residue vector and every interval
of length $2\eta$, at most one signed head pattern can place the
total log difference in the interval. The probability of that
head pattern is at most $\prod_{p\in S}(1-2/p)$. Averaging
over the complementary residue vector proves the claim, uniformly
over all larger finite rosters.
\end{proof}

For an actual nonnegative integer $n$, put
$s_i(n)=\log\phi(n+i)-\log(n+1)$. This common normalization
preserves every strict comparison. Its finite surrogate is
$s_{z,i}(n)=\log u_z(n+i)$, periodic in $n$ with period
$Q_z=\prod_{p\le z}p$. For every $i\in\{1,2,3,4\}$,
\[
 \frac1N\sum_{0\le n<N}
       \sum_{\substack{p>z\\p\mid n+i}}\log\frac p{p-1}
 \le \frac{2(N+i)}{Nz}.
\]
Indeed the count of multiples of $p$ in the range is at most
$(N+i)/p$, while $\log(p/(p-1))\le2/p$ and
$\sum_{m>z}m^{-2}\le1/z$.
The additional normalization term
$\log((n+i)/(n+1))$ is at most $(i-1)/(n+1)$.
Consequently, after deleting a fixed initial segment of length $M$
on which this term might exceed a chosen half-margin, the
frequency of $\lvert s_i(n)-s_{z,i}(n)\rvert>\delta$
is at most
\[
 \frac{M}{N}+\frac{4(N+i)}{\delta zN}.
\]
If every coordinate error is at most $\delta$, disagreement of
a strict comparison requires
$\lvert s_{z,i}-s_{z,j}\rvert\le2\delta$.
The same alternatives cover an actual tie.
Each finite periodic event has a frequency differing from its
one-period frequency by at most $Q_z/N$; the latter equals
its exact finite CRT probability.

To prove existence of density without any infinite random model,
fix an error tolerance and apply Lemma~\ref{lem:finiteanti} to
the finitely many edges of the comparison pattern. Choose
$\delta=\eta/2$, then a fixed sufficiently large $z$, and
finally take $N$ large. The union bound over edges and the four
coordinate errors makes the discrepancy between the arithmetic
frequency and the \emph{same fixed} finite CRT probability
arbitrarily small for all sufficiently large $N$. This proves the
Cauchy criterion in $\mathbb R$ and hence existence of the actual
density. The analogous estimate for an actual tie gives density
zero. In particular the strict natural union has the same density
as $\mathcal N$.

The moment and branch arguments in Sections~4--6 hold uniformly
for every finite roster of all primes $\le z$, $z\ge19$, because
every omitted tail sum only decreases. The formalization proves
those finite bounds in the actual dependent CRT residue space,
with the exact finite roster cardinalities, conditional weights
and rational inequalities. The preceding Cauchy argument transfers
the bounds to the literal arithmetic densities.

\paragraph{Kernel verification.}
The accompanying 28 Lean~4 source modules prove all of the
foregoing finite transfers and exact bounds, including all 24
strict permutation densities and the zero density of literal
totient ties. The theorem
\texttt{Erdos415Strict.strict\_union\_counterexample}
states existence of the two actual natural densities (sampling
$1\le n\le N$), the exact upper and lower bounds of
Theorem~\ref{thm:main}, and their strict inequality.
The definition \texttt{strictNaturalFrequency} excludes both
within-pair ties, and
\texttt{strictNaturalFrequency\_literal} identifies it with
the exact four-way union; the alternatives are proved disjoint.
The theorem \texttt{every\_strict\_permutation\_density}
quantifies over every permutation of $\{1,2,3,4\}$.

The supplied replay uses Lean~4.35.0-rc2 and the Mathlib revision:\par\noindent
\texttt{065356127b1dc0016f66b7283ce0ce2c4055aa55}.
The terminal declarations have only the three standard axioms
\texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound}; no distribution hypothesis, postulated
anti-tie lemma, imported result about this problem, extra axiom,
or \texttt{sorry} is used.

\appendix
\section{Exact arithmetic certificate}
The following stand-alone Python 3 program uses the standard
library's arbitrary precision integers and exact fractions only.
It verifies all rational moment inequalities in
\eqref{eq:rationalmoments}, the directed sum in Section~5, and
the lower bound and strict comparison in Section~6. Each
subset is enumerated once; the companion exact reference output
is given after the listing.
\begin{lstlisting}[basicstyle=\ttfamily\small,breaklines=true]
#!/usr/bin/env python3
"""Exact finite certificate for the strict-frequency comparison in the paper.

Requires only Python 3's standard library.  All values are exact rational
numbers; decimals in the paper are explanatory and are not used.
"""
from fractions import Fraction as F
from itertools import combinations
from math import prod

def moments(first):
    # Integral upper bounds for sums over eight mod-30 progressions.
    mu = sum((F(1,a*a)+F(1,30*a) for a in first), F(0))
    var = sum((F(1,a**3)+F(1,60*a*a) for a in first), F(0))
    return mu, var, mu*mu+var

m, v, m2 = moments([31,37,41,43,47,49,23,29])
assert m < F(3,200)
assert m2 < F(3,5000)
m, v, m2 = moments([7,11,13,17,19,23,29,31])
assert m2 < F(47,5000)

P = (3,5,7,11,13,17,19)
D = 10**12
den = prod(P)
total = 0
case_count = [0,0,0]
total_weight = 0
for r in range(len(P)+1):
    for subset in combinations(P,r):
        a = prod(p-1 for p in subset)
        b = prod(subset)
        w = prod(p-1 for p in P if p not in subset)
        total_weight += w
        if 2*a <= b:
            case, t = 0, F(1)
        else:
            rho = F(2*a, 2*a-b)
            choices = (F(1),F(3,200)*rho,F(3,5000)*rho*rho)
            case = min(range(3), key=lambda j: choices[j])
            t = choices[case]
        case_count[case] += 1
        x = D*F(w,den)*t
        total += (x.numerator+x.denominator-1)//x.denominator

assert total_weight == den
assert case_count == [42,3,83]
assert total == 39538221652
upper = F(total,D)
lower = (2-F(47,5000)*(2*16+3*9+F(15,7)**2))/30
assert lower == F(28629,612500)
assert upper < F(1,25) < lower
print("PASS: 128 cases; branches",case_count)
print("upper =",upper,"(ceiling numerator",total,")")
print("lower =",lower)
print("gap   =",lower-upper)
\end{lstlisting}

\noindent Output:
\begin{verbatim}
PASS: 128 cases; branches [42, 3, 83]
upper = 9884555413/250000000000 (ceiling numerator 39538221652 )
lower = 28629/612500
gap   = 88236784763/12250000000000
\end{verbatim}

\section*{AI assistance and reproducibility}
This manuscript and its formalization were developed with AI-assisted mathematical research and proof engineering under the author's direction. The new theorem is independently reproducible using the supplied source files, exact arithmetic certificate and Lean kernel checks. The cited prior results are separate from the new Lean formalization.


\begin{thebibliography}{99}
\bibitem{EG}
P. Erd\H{o}s and R. L. Graham,
\emph{Old and New Problems and Results in Combinatorial Number Theory},
Monographies de L'Enseignement Math\'ematique 28,
Geneva, 1980, p.~82.
\href{https://mathweb.ucsd.edu/~ronspubs/80_11_number_theory.pdf#page=78}
 {Author's scan, printed page 82.}

\bibitem{Erdos36}
P. Erd\H{o}s, On a problem of Chowla and some related problems,
\emph{Proc. Cambridge Philos. Soc.} 32 (1936), 530--540.

\bibitem{PPT}
P. Pollack, C. Pomerance, and E. Trevi\~no,
Sets of monotonicity for Euler's totient function,
\emph{Ramanujan J.} 30 (2013), 379--398, doi:10.1007/s11139-012-9386-6.
\href{https://campus.lakeforest.edu/trevino/monotone4.pdf}
 {Author manuscript.}

\bibitem{ChojeckiApril}
\emph{A strict-order resolution of Erd\H{o}s Problem \#415 for
consecutive totients}, circulation draft of 18 April 2026,
posted by P. Chojecki on 19 April 2026.
\href{https://www.ulam.ai/research/erdos415.pdf}{Preprint.}

\bibitem{ChojeckiJuly}
P. Chojecki, \emph{Consecutive totient patterns},
13 July 2026, Theorem 1.1 and Propositions 1.2--1.3.
\href{https://www.ulam.ai/research/erdos415-sol.pdf}{Preprint.}

\bibitem{Nashar}
M. Nashar, \emph{A complete self-contained Lean 4 formalization
of Erd\H{o}s Problem \#415 on consecutive totient orderings},
1 January 2027, v5, Theorem 2.1(3), Section 6.
\href{https://aixiv.online/abs/2701.00573}{aiXiv:2701.00573.}

\bibitem{audit}
Erd\H{o}s Problems research wiki, priority and scope assessment of
Chojecki's papers (updated 22 December 2026).
\href{https://erdosproblems.ai/wiki/problems/arithmetic_functions/E0415/claims/2026_04_19_chojecki}
 {Research record.}
\bibitem{LucaStanica}
F. Luca and P. St\u{a}nic\u{a}, \emph{Linear equations with the Euler totient function}, author manuscript dated 13 February 2007, Corollary~2.2. \href{https://faculty.nps.edu/pstanica/research/PhibonacciAA.pdf}{Manuscript.}

\bibitem{Kobayashi}
M. Kobayashi, A generalization of a series for the density of abundant numbers,
\emph{International Journal of Number Theory} 12 (2016), 671--677.
\href{https://doi.org/10.1142/S1793042116500445}{doi:10.1142/S1793042116500445}.

\bibitem{PomeranceCoprime}
C. Pomerance, Coprime permutations, \emph{Integers} 22 (2022), p.~7, Eq.~(3).
\href{https://math.dartmouth.edu/~carlp/perm4.pdf#page=7}{Author manuscript.}

\end{thebibliography}
\end{document}